\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,hmargin=1.04in,top=.85in,bottom=.88in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{14568A}
\newcommand{\papertitle}{Prime Lambert sums at powers of one base}
\usepackage[colorlinks=true,allcolors=linkblue,pdfauthor={twinheterodox},
 pdftitle={\papertitle},pdfsubject={Linear independence and irrationality of prime Lambert sums}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathcal P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dist}{\operatorname{dist}}

\title{\Large\bfseries\papertitle}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{November 29, 2026}
\begin{document}
\maketitle

\begin{abstract}
Let \(P\) be any infinite set of primes and put
\(L_P(b)=\sum_{p\in P}(b^p-1)^{-1}\) for integers \(b\ge2\). We prove that
\(1,L_P(b),L_P(b^2),L_P(b^3),\ldots\) are linearly independent over
\(\Q\). More generally, finitely many powers of the base may carry different
bounded integer weights at every prime. Their sum is rational precisely
when only finitely many pairs of powers and primes have nonzero weight.
Our criterion for prime-divisor sums allows a different weight at
each prime, with a common period. It also proves joint independence for sums with distinct
cyclotomic denominators, including \(b^p-1\), \(b^p+1\), and
\(b^{2p}+b^p+1\).
As a special case, we obtain an elementary proof of Tao and Ter\"av\"ainen's
theorem that Erd\H{o}s's prime sum \(\sum_p(2^p-1)^{-1}\) is irrational.
\end{abstract}

\section{A question about two bases}

For an infinite set \(P\) of primes and an integer \(x\ge2\), write
\(L_P(x)=\sum_{p\in P}(x^p-1)^{-1}\). Consider two values of this function,
\[
 L_P(2)=\sum_{p\in P}\frac1{2^p-1},
 \qquad L_P(4)=\sum_{p\in P}\frac1{4^p-1}.
\]
The denominators are related at every prime. In particular,
\[
 L_P(2)-2L_P(4)=\sum_{p\in P}\frac1{2^p+1}.
\]
Both \(L_P(2)\) and \(L_P(4)\) are known to be irrational
\cite[Theorem~1.1]{jha}. Could this difference, or any other nontrivial
rational linear combination of the two, be rational? The following theorem
answers this even when the primes used at the two bases differ.

\begin{theorem}\label{thm:powers}
Fix an integer \(b\ge2\) and a finite set \(I\) of distinct positive integers.
For \(j\in I\) and primes \(p\), let \(a_{j,p}\) be uniformly bounded integers.
Then
\[
       \sum_{j\in I}\sum_p \frac{a_{j,p}}{b^{jp}-1}\in\Q
       \quad\Longleftrightarrow\quad
       a_{j,p}=0\ \text{for every \(j\in I\) and all sufficiently large \(p\)}.
\]
\end{theorem}

For instance, take \(a_{j,p}=a_j\ind_{p\in P_j}\). Clearing the denominators
of a proposed rational relation gives the following consequence.

\begin{corollary}\label{cor:powers}
Fix an integer \(b\ge2\) and choose an infinite set of primes \(P_j\) for each \(j\ge1\).
The numbers \(1,L_{P_1}(b),L_{P_2}(b^2),L_{P_3}(b^3),\ldots\) are
linearly independent over \(\Q\). In particular all \(P_j\) may be the same set.
\end{corollary}

\newpage
Erd\H{o}s asked about the unweighted sum over all primes
\cite[p.~222]{erdos}. Pratt proved its irrationality conditional on a prime
tuples conjecture \cite[Theorem~1.3]{pratt}. Tao and Ter\"av\"ainen proved
it unconditionally at base two and described the extension to every
positive integer base \(b\ge2\) \cite[Theorem~1.3 and the discussion after it]{tt}.
Taking \(b=2\), \(I=\{1\}\), and \(a_{1,p}=1\) for every prime in
Theorem~\ref{thm:powers} gives an elementary proof of their base-two result.
Jha's criterion for additive functions gives the case of a single base
with arbitrary bounded integer prime weights \cite[Theorem~1.1]{jha}.
The opening difference illustrates the extra difficulty. Discard the
prime two and take any odd \(p\in P\). In the expansion in powers
of \(1/2\), the coefficients at \(2,p,2p\) are \(0,1,-1\), so
coprime additivity fails. Duverney and Tachiya proved joint independence
at powers of two for Lambert sums over all squarefree exponents
\cite[Corollary~1.2 and Example~1.1]{dt}. Here the primes and their weights at
each power can be chosen independently.

We formulate a criterion for the coefficients of \(b^{-n}\). Choose an
integer \(D\ge1\). To each prime \(p\) assign a function
\(c_p:\Z/D\Z\to\Z\). Write
\[
 F(n)=\sum_{p\mid n}c_p(n),\qquad
 \PP=\{p:c_p\text{ is not identically zero}\}.
\]
Thus a given prime contributes only at its multiples, and its contribution
can vary with the residue of the multiple. Assume that
\(\sup_{p,r}|c_p(r)|<\infty\). Since \(|F(n)|\ll\log(2n)\), the series below
converges absolutely.

\begin{theorem}\label{thm:periods}
For integers \(b\ge2\) and \(D\ge1\), and for the bounded integer functions
\(c_p\) above, \(\sum_{n\ge1} F(n)b^{-n}\) is rational if and only if
\(\PP\) is finite.
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{thm:powers}]
We may take \(I\) nonempty and put \(D=\operatorname{lcm}_{j\in I}j\).
The finitely many primes dividing \(D\) give rational contributions.
For \(p\nmid D\), the coefficient of \(b^{-n}\) in \(1/(b^{jp}-1)\)
is \(\ind_{p\mid n}\ind_{j\mid n}\). Take
\[
 c_p(r)=\sum_{\substack{j\in I\\j\mid r}}a_{j,p}
       \quad(p\nmid D),\qquad c_p=0\quad(p\mid D).
\]
If a column \((a_{j,p})_{j\in I}\) is nonzero, let \(j_0\) be its smallest
index with \(a_{j_0,p}\ne0\). Then \(c_p(j_0)=a_{j_0,p}\).
The prime sets in the two finiteness criteria therefore agree up to
the primes dividing \(D\). Apply Theorem~\ref{thm:periods}.
\end{proof}

Section~\ref{sec:cyclotomic} gives an application that uses all the
residues modulo \(D\). For instance, one may independently select the
primes used in the three sums with denominators \(2^p-1\), \(2^p+1\),
and \(4^p+2^p+1\). If each set is infinite, the three sums together
with \(1\) are linearly independent.

\paragraph{How the proof uses the prime set.}
If \(\sum_{p\in\PP}1/p<\infty\), we can prescribe residues at more and
more primes while losing arbitrarily little on average at the other
primes. Changing the residue at one large prime will give a nonzero
difference smaller than the spacing between integers. This adapts the
residue argument for signed Lambert sums \cite[\S2]{sparse}. For the
special sums in Theorem~\ref{thm:powers}, the convergent case also follows
from the signed reciprocal-summability theorem \cite[Theorem~1]{sparse}.
Erd\H{o}s proved the unit-coefficient case for pairwise coprime exponents
of finite reciprocal sum and stated that coprimality could be dropped
\cite[p.~222]{erdos}. Cook proved this extension \cite[Appendix~A]{cook}.

When \(\sum_{p\in\PP}1/p=\infty\), we combine integer tails as in
Tao--Ter\"av\"ainen \cite[\S5]{tt}. At base two, four depths give each tail
a factor \(1/16\). A shifted integer of size \(O(X)\) has \(O(1)\) prime divisors
above \(X^{1/16}\). Counting them gives an \(O(1)\) error bound with the
binary cube's sixteen tails per block. Our twelve tails give \(O((12/16)^g)\)
after \(g\) blocks. We choose the sampling interval so the remaining primes
contribute variance near \(1/12\), however slowly the reciprocal sum diverges.
The second and fourth moments then rule out concentration near the integers.

\section{Changing one prime residue}

If \(\PP\) is finite, then \(F\) is periodic and its series is rational
by geometric summation. For the rest of the proof suppose that \(\PP\)
is infinite and the series rational. Multiply all the \(c_p\) by a
common positive integer to make the series an integer, and let
\(J=\sup_{p,r}|c_p(r)|\) after this normalization. For every \(n\ge0\)
divisible by \(D\), its tail
\begin{equation}\label{eq:tails}
 T(n)=\sum_{k\ge1}b^{-k}\sum_{p\mid n+k}c_p(k)
\end{equation}
is an integer. Indeed, multiply the original series by \(b^n\) and
subtract its finite integer prefix.

Assume first that \(\sum_{p\in\PP}1/p<\infty\). The contribution of
prime \(p\) to a tail starting at \(n\equiv r\bmod p\) is
\[
                G_p(r)=\sum_{\substack{k\ge1\\k\equiv-r\bmod p}}c_p(k)b^{-k}.
\]
The all-zero prescription gives \(T(0)\). We will change its residue
at a single prime \(p_0\nmid D\). No integer has a nonzero residue there
and residue zero at all the other active primes. We approximate these
residues on finite sets of primes to prove that in both cases
\begin{equation}\label{eq:grid}
                         \sum_p G_p(r_p)\in\Z .
\end{equation}
The series converges absolutely because \(|G_p(0)|\le J/(b^p-1)\).

Fix \(U>\max(D,p_0)\). Use the Chinese remainder theorem to sample
\(N<n\le2N\) on one progression \(n\equiv0\bmod D\),
\(n\equiv r_p\bmod p\) for \(p\in\PP,\ p\le U\). Let \(W_U\) be its
modulus. The part of \eqref{eq:tails} from these primes is the constant
\(\sum_{p\le U}G_p(r_p)\). For \(k\le N\) every prime dividing \(n+k\)
is at most \(3N\). A prime \(p>U\) is coprime to \(W_U\) and divides
\(n+k\) with probability \(1/p+O(W_U/N)\), uniformly in \(k\).
Let \(A(x)=\#\{p\in\PP:p\le x\}\). The reciprocal summability gives
\(A(x)=o(x)\), since \(A(x)/x\le A(y)/x+\sum_{y<p\le x,\,p\in\PP}1/p\)
for fixed \(y\). The expected absolute contribution from these primes
and \(k\le N\) is at most
\[
 \frac{J}{b-1}
 \left(\sum_{\substack{p>U\\p\in\PP}}\frac1p+
                       O\!\left(\frac{W_U A(3N)}{N}\right)\right).
\]
For \(k>N\), the full absolute bound \(O_J(\sum_{k>N}b^{-k}\log(2N+k))\)
tends to zero. First let \(N\to\infty\) with \(U\) fixed. The distance of
the finite constant from \(\Z\) is bounded by the remaining reciprocal
tail times \(J/(b-1)\). Letting \(U\to\infty\) proves \eqref{eq:grid}.

Take an arbitrarily large \(p\in\PP\) coprime to \(D\) and choose
\(\lceil p/2\rceil\le h<\lceil p/2\rceil+D\) with \(c_p(h)\ne0\).
For \(p>2D+2\) we have \(h<p\). The all-zero prescription and the one
with \(r_p=-h\) give two integers. Their difference is
\[
 G_p(-h)-G_p(0)=c_p(h)b^{-h}+O_{b,J}(b^{-p}).
\]
Since \(|c_p(h)|\ge1\) and \(p-h\to\infty\), this difference is nonzero
and tends to zero. This proves the theorem in the convergent case.

\newpage
\section{Four depths with twelve signed tails}

We now assume \(\sum_{p\in\PP}1/p=\infty\). We will combine tails
starting at integers \(m=(n-B)/q\). Multiplying their \(k\)th arguments
by \(q\) replaces \(m+k\) by \(n+kq-B\). If \(q=1+Au\) and \(B=Av\),
this becomes \(n+k+A(ku-v)\). Equal projections \(ku-v\) therefore
give the same shifted argument. We seek signed pairs \((u,v)\) whose
first \(K\) projections cancel and whose later projections separate.
One group of four depths illustrates both requirements. In directions
\((2,2),(3,6),(1,4)\) take all subset sums with sign given by parity of
the subset size. The middle vector equals the sum of the outer two, so
these two copies cancel. The table gives the six remaining pairs.
\[
\begin{array}{c|rrrrrr}
u       &0&1&2&4&5&6\\
v       &0&4&2&10&8&12\\
\text{sign}&+&-&-&+&+&-\\ \hline
4u-v    &0&0&6&6&12&12\\
5u-v    &0&1&8&10&17&18
\end{array}
\]
At depth four equal values have opposite signs. At depths one and two
the same cancellation follows by flipping the corresponding direction.
A fourth binary choice in direction \((1,3)\), placed at a larger
scale, cancels depth three as well. From the project directory,
\texttt{python3 checks/check\_signed\_tails.py} checks cancellation at all
\(K\) early depths and distinctness within each of the next \(K^2\) depths
for one through four blocks.

\begin{lemma}\label{lem:config}
Let \(K=4g\), \(H=K^2\) and \(s=12^g\). There are \(s\) integer pairs
\((u,v)\) with distinct nonnegative \(u\), \(0\le v\le Ku\), and signs
\(\sigma_u=\pm1\) summing to zero. For \(1\le k\le K\) the sum of the
signs on every fiber of \(ku-v\) vanishes. For \(K<k\le K+H\), its
values at a fixed \(k\) are pairwise distinct. Moreover
\(\log(2+\max u)=O(K\log(2K))\).
\end{lemma}
\begin{proof}
Set \(C=10(K+H+1)\). For the block \(\ell+1,\ldots,\ell+4\), with
\(\ell=4a,\ 0\le a<g\), use steps
\((2,3,C,1)C^{2a}\) in the first coordinate. Step \(i\) has its second
coordinate equal to \(i\) times its first. Flipping this step preserves
\(iu-v\) and changes the sign. In the radix place \(C^{2a}\) the
surviving digits \((U,V)\) are exactly the table's pairs with the
second digit increased by \(\ell U\). In place \(C^{2a+1}\) we
independently choose \((0,0)\) or \((1,\ell+3)\). There are twelve
choices per block, all with distinct digits of \(u\). Merging
opposite copies preserved every early signed projection. Also
\(u<C^{2g}\), and \(v\le Ku\) follows by summing the steps.

At any retained depth set \(w=k-\ell\ge5\). The successive first-place
projection digits are
\[
                 0,\quad w-4,\quad 2w-2,\quad 4w-10,\quad
                       5w-8,\quad 6w-12.
\]
They are strictly increasing, and the other place has digits \(0,w-3\).
All lie in \([0,C)\), so uniqueness of the radix expansion separates
the surviving pairs.
\end{proof}
Products of direction binomials are a classical construction of signed
arrays with vanishing line sums \cite[\S2]{hajdu}. In the three directions
above the product is \((1-x)(1-y)(1-xy)\) after a monomial substitution.
The displayed digits also ensure separation in the later projections.

\section{A common progression and a prime cutoff}

For the pairs in Lemma~\ref{lem:config} write
\[
 A=D(K+H+1)\prod_{u<u'}(u'-u),\quad q_u=1+Au,\quad B_u=Av,\quad
 r_{u,k}=kq_u-B_u=k+A(ku-v).
\]
The \(q_u\) are coprime to \(D\) and pairwise coprime. Indeed, a prime
dividing \(q_u\) cannot divide \(A\), while one dividing both \(q_u,q_{u'}\)
would divide \(u-u'\), hence \(A\). The value \(q_0=1\) causes no restriction.
All \(sH\) retained shifts \(r_{u,K+h}\), \(1\le h\le H\), are distinct.
At the same depth use the lemma, and at different depths reduce modulo
\(A>H\).

Choose \(n_0\equiv0\bmod D,\ n_0\equiv B_u\bmod q_u^2\) for every \(u\).
Let \(W\) be \(D\prod_u q_u^2\) times the product of the positive
differences between all distinct retained shifts. Work on \(n\equiv
n_0\bmod W\). For every large enough \(n\) on this progression,
\(m_u=(n-B_u)/q_u\) is a positive multiple of \(q_u\) and \(D\).
Both \(m_u+k\) and \(q_u(m_u+k)=n+r_{u,k}\) are congruent to \(k\bmod D\).
Consequently the weights match even when they vary with the prime, and
\[
 F(n+r_{u,k})-F(m_u+k)
          =\sum_{p\mid q_u} c_p(k)\bigl(1-\ind_{p\mid k}\bigr).
\]
The right side is fixed on the progression. By \eqref{eq:tails}, each
tail at \(m_u\) is an integer. The first \(K\) depths of the signed
sum of the dilated tails vanish by Lemma~\ref{lem:config}, since at
each depth the argument of \(F\) depends only on \(ku-v\). Consequently
there is a fixed \(\beta\in\mathbb R\) such that on this progression
\begin{equation}\label{eq:signed-tail}
                \sum_{k>K} b^{-k}\sum_u \sigma_u F(n+r_{u,k})
                       \equiv\beta\pmod 1.
\end{equation}

For \(p\nmid W\), at most one retained shift vanishes after adding any
residue \(n\bmod p\), so squaring produces no cross terms. The signs sum to
zero at each depth. Under a uniform residue the prime's contribution
therefore has mean zero and variance \(\lambda B_p/p\), where
\[
 \lambda=s b^{-2K},\qquad B_p=\sum_{h=1}^H b^{-2h}c_p(K+h)^2.
\]
When \(H\ge D\), the first \(D\) retained depths meet every residue modulo \(D\), so
\[
 b^{-2D}\le B_p\le J^2/(b^2-1)\quad (p\in\PP),
 \qquad B_p=0\quad(p\notin\PP).
\]
An integer \(z\) satisfies \(z^2\le z^4\). We will keep finitely many
primes and depths in \eqref{eq:signed-tail} and compare two independent
samples of this truncated sum. When its variance tends to \(\nu\),
the second moment of their difference minus its fourth moment has lower
bound \(2\nu-12\nu^2+o(1)\). Any \(0<\nu<1/6\) gives a contradiction,
and \(1/12\) maximizes the margin. Fix \(g\) large enough that \(H\ge D\)
and take \(R\) to be the first prime for which
\begin{equation}\label{eq:crossing}
        V=\lambda\!\!\sum_{\substack{p\le R\\p\nmid W}}\frac{B_p}{p}
                   \ \ge\ \nu,\qquad \nu=\frac1{12},
             \qquad X=R^{16}.
\end{equation}
For each such \(g\), \(B_p\ge b^{-2D}\) on \(\PP\), and omitting the finitely
many primes dividing \(W\) preserves the divergence of \(\sum_{p\in\PP}1/p\).
Thus \(R\) exists. The last variance increment is \(O_{b,J}(\lambda)\), so
\(V=\nu+o(1)\) as \(g\to\infty\). The scale \(X=R^{16}\) allows a fourth-moment
comparison with error \(O(WR^8/X)\). The two bounds on \(B_p\) give
\begin{equation}\label{eq:mass}
 \sum_{\substack{p\le R,\ p\in\PP\\p\nmid W}}\frac1p\ll_{b,D}\lambda^{-1},
 \qquad \log\log R\gg_{b,J}\lambda^{-1}.
\end{equation}
For the second inequality use the elementary Mertens estimate
\(\sum_{p\le x}1/p=\log\log x+O(1)\). There is no lower bound on the
proportion of primes that belong to \(\PP\).

The interval \((X,2X]\) now contains enough points in our progression.
Indeed, there are at most \(s^2\) factors in the product defining \(A\).
The size of \(u\) in Lemma~\ref{lem:config} gives \(\log A\le\exp(O_D(K))\).
The same bound holds for \(\log(2+q_u+|B_u|)\) and then for \(\log W\),
since it uses at most \((sH)^2\) differences. On the other hand,
\(\lambda^{-1}=(b^8/12)^g\) grows exponentially in \(K\). By
\eqref{eq:mass}, \(W=R^{o(1)}\), and all the \(q_u,|B_u|\) are
\(R^{o(1)}\). These estimates need no upper bound on \(R\).

\section{Four moments distinguish the remaining tails}

Choose \(n\) uniformly in \((X,2X]\) on the prescribed progression.
Remove the terms from \(p\mid W\) at all depths \(k>K\). They contribute
a constant because both their divisibility and their weights \(c_p(k)\)
are fixed. For \(p>R\), every shifted integer \(n+r_{u,k}\) is positive
and at most \((k+2)X\). It has at most \(16(1+\log(k+2)/\log X)\) such
prime factors. Summing this bound against the absolute weights at all
\(k=K+h,\ h\ge1\), costs
\[
 O_{b,J}\!\left(s b^{-K}\left(1+\frac{\log(K+3)}{\log X}\right)\right)=o(1)
\]
uniformly in \(n\), since \(s b^{-K}\le(3/4)^g\).

It remains to truncate the small primes at \(h=H\). For every
\(p\le R\) outside \(W\), one residue in the progression gives
\(\Pr(p\mid n+r)=1/p+O(W/X)\), uniformly in the shift \(r\). Summing
over the active primes using \eqref{eq:mass}, the expected absolute
error from the depths \(h>H\) is at most
\[
 O_{b,D,J}\!\left(s b^{-K-H}\left(\lambda^{-1}+RW/X\right)\right)=o(1).
\]
Indeed \(s b^{-K-H}\lambda^{-1}=b^{K-H}\). Counting only active primes
in this estimate allows the cutoff to grow arbitrarily fast for a thin
prime set.

Write
\[
 T_1(n)=\sum_{\substack{p\le R\\p\nmid W}} X_p(n),\qquad
 X_p(n)=\sum_{h=1}^H\sum_u \sigma_u b^{-K-h}c_p(K+h)
                         \ind_{p\mid n+r_{u,K+h}} .
\]
The fixed residue of the full signed sum and the two error bounds give
some \(\alpha\), independent of \(n\), such that
\(\E\dist(T_1(n)-\alpha,\Z)=o(1)\).

For comparison take independent uniform residues \(U_p\bmod p\),
and put \(Z_p=X_p(U_p)\), \(T_*=\sum Z_p\) over the same primes.
The sum of the signs vanishes at each depth, and at most one retained
term contributes at any residue. Thus
\[
 \E Z_p=0,\quad |Z_p|\le Jb^{-K-1},\quad \E Z_p^2=\lambda B_p/p.
\]
By \eqref{eq:crossing}, \(\E T_*^2=V\to\nu\). Expanding the fourth
moment and using independence gives
\[
 \E T_*^4=\sum_p \E Z_p^4+6\sum_{p<q}\E Z_p^2\,\E Z_q^2
          \le J^2 b^{-2K-2}V+3V^2.
\]

For \(1\le m\le4\), each product in the expansion of \(T_1^m\) has
period \(d\le R^m\), coprime to \(W\), and magnitude at most one for
large \(g\). The CRT identifies its full-period average with the
corresponding model average, including tuples with repeated primes.
Counting complete periods of progression points gives error \(O(dW/X)\)
for each of at most \(R^m\) ordered tuples. Hence
\[
       |\E T_1^m-\E T_*^m|\ll W R^{2m}/X=o(1).
\]
This finite comparison of moments follows the residue-model argument
of Tao--Ter\"av\"ainen \cite[\S5]{tt} and its signed-prime version
\cite[\S\S3--4]{signed}.

Take an independent copy \(T_1'\) of the actual sample and let
\(\Delta=T_1-T_1'\). The common translate \(\alpha\) cancels, whence
\(\E\dist(\Delta,\Z)=o(1)\). The transferred moments give
\[
 \E\Delta^2=2\nu+o(1),\qquad
 \E\Delta^4=2\E T_1^4-8\E T_1\,\E T_1^3+6(\E T_1^2)^2
                          \le12\nu^2+o(1).
\]
Here \(\E T_1=o(1)\) and \(|\E T_1^3|\le(\E|T_1|^4)^{3/4}=O(1)\).
Every integer \(z\) satisfies \(z^2\le z^4\). Quantitatively, for
every real \(x\),
\[
                  x^2-x^4\le 2\dist(x,\Z).
\]
For \(|x|\ge1\) the left side is nonpositive. For \(z=|x|\le1\) it
equals \(z(1-z)\,z(1+z)\le2\min(z,1-z)\). It follows that
\[
       2\E\dist(\Delta,\Z)\ \ge\ 2\nu-12\nu^2-o(1)
                                \ =\ \tfrac1{12}-o(1).
\]
This contradicts the distance estimate and completes the proof of
Theorem~\ref{thm:periods}.

\section{Cyclotomic denominators}\label{sec:cyclotomic}

For a fixed positive integer \(d\), allow the prime \(p\) to carry a
polynomial \(P_p(x)=\sum_{i=0}^{d-1}a_{p,i}x^i\) with uniformly bounded
integer coefficients. Theorem~\ref{thm:periods} gives
\begin{equation}\label{eq:numerators}
 \sum_p\frac{P_p(b^p)}{b^{dp}-1}\in\Q
 \quad\Longleftrightarrow\quad
 P_p=0\ \text{for all sufficiently large primes }p.
\end{equation}
Indeed, expansion at \(x=b^p\) gives the coefficient \(a_{p,-t\bmod d}\)
at \(b^{-pt}\) for \(t\ge1\), since \(x^i/(x^d-1)=\sum_{k\ge1}x^{i-dk}\).
For \(p\nmid d\) this defines the periodic weight
\(c_p(n)=a_{p,-p^{-1}n\bmod d}\) at multiples of \(p\). The subscripts
run through all \(d\) residues, so the weight vanishes identically
exactly when \(P_p=0\). If \(d=1\), the weight is simply the constant
coefficient. The finitely many primes dividing \(d\) contribute a
rational number.

\begin{corollary}\label{cor:cyclo}
For each \(m\ge1\) choose an infinite set \(P_m\) of primes and let
\(\Phi_m\) be the \(m\)th cyclotomic polynomial. For every integer
\(b\ge2\), the numbers
\[
                 1,\qquad \sum_{p\in P_m}\frac1{\Phi_m(b^p)}
                           \quad(m=1,2,3,\ldots)
\]
are linearly independent over \(\Q\).
\end{corollary}
\begin{proof}
Suppose a finite combination with integer coefficients \(a_m\), indexed
by a nonempty finite set \(M\), is rational. Put
\(d=\operatorname{lcm}_{m\in M}m\). With common denominator \(x^d-1\)
the numerator at a prime \(p\) is
\[
            P_p(x)=\sum_{\substack{m\in M\\p\in P_m}}
                     a_m\,\frac{x^d-1}{\Phi_m(x)}.
\]
These are integer polynomials of degree less than \(d\) with uniformly
bounded coefficients. Take any \(m\) with \(a_m\ne0\) and any \(p\in P_m\).
At a primitive \(m\)th root of unity, all terms except the \(m\)th
vanish. Its cofactor is nonzero since the roots of \(x^d-1\) are simple.
This makes \(P_p\ne0\) at every prime of the infinite set \(P_m\),
contradicting \eqref{eq:numerators}.
\end{proof}

The proof also allows uniformly bounded integer coefficients \(a_{m,p}\)
for finitely many \(m\). Evaluation at a primitive \(m\)th root detects
any nonzero entry in the column at \(p\). Thus rationality is again
equivalent to finite support. In particular one can choose a sign
\(\varepsilon_p\in\{-1,1\}\) and a denominator \(b^p+\delta_p\) with
\(\delta_p\in\{-1,1\}\) separately for every \(p\) in an infinite set.
The sum of \(\varepsilon_p/(b^p+\delta_p)\) is always irrational.

For \(m=3\), the expansion
\[
 \frac1{x^2+x+1}=\frac{x-1}{x^3-1}
   =\sum_{k\ge1}\bigl(x^{-(3k-1)}-x^{-3k}\bigr)
\]
distinguishes the exponents \(t\equiv1\) and \(t\equiv2\bmod3\).
Both are coprime to three. Their different coefficients explain why a
weight depending on the full residue of \(n/p\) gives more than the
divisibility conditions used for Theorem~\ref{thm:powers}.

\paragraph{Verification.}
Two AI collaborators separately reviewed the mathematics and the exposition
of the November 29, 2026 draft, including the choice of prime cutoff
and the cyclotomic application. An independent audit of the November 29
reader draft checked both cases of Theorem~\ref{thm:periods}, the deductions
at different powers and cyclotomic denominators, and the exposition.
The auditor's code verified all 40 early-depth cancellations and distinctness
within each retained depth for \(5{,}566{,}656\) projections through four blocks.
From the project directory, \texttt{make check} reproduces these counts,
tests exact single-prime residue changes, finds the three variance cutoffs,
and checks the conversion of 729 signed cyclotomic columns into periodic
weights. The limiting estimates are proved in Sections~2--5.

\end{document}